\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\1}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\hypersetup{pdftitle={Moment conditions and critical constants for uniform mixing},pdfauthor={Obinna Okechukwu},
 pdfsubject={Probability theory. Moment conditions and critical constants for uniform mixing},pdfkeywords={uniform mixing, Lindeberg condition, variance growth, invariance principle}}
\title{Moment conditions and critical constants for uniform mixing}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How much integrability compensates for a slow rate of uniform mixing? Peligrad's Lindeberg condition is stated at the standard deviation of the sum, a scale which may itself be much smaller than the square root of the sample size. We determine when a condition on the marginal alone suffices. For a nonincreasing rate $h(k)\to0$ put $A(x)=\sum_{1\le j\le\log_2 x}h(2^j)/\sqrt j$ and assume $A(x)\to\infty$. Among centered strictly stationary sequences with diverging partial-sum variance, $\phi=O(h)$ and $\mathbb E X_0^2 L(|X_0|)<\infty$ guarantee the variance-normalized central limit theorem exactly when $\log L(x)/A(x)\to\infty$. Here $L\ge1$ is any finite nondecreasing weight. The sufficient condition gives the functional limit. In the converse, even arbitrary affine normalization can fail. We bound the two critical rate constants in terms of the lower limit of $\log L(x)/A(x^2)$. A comparison across overlapping scales controls the loss of variance, and a concave majorant allocates the corrections in the examples.
\end{abstract}


\section{Introduction}
Given a bound on uniform mixing, which marginal moments force the central limit theorem? Let $X$ be strictly stationary and centered, $S_n=\sum_{i=1}^n X_i$, and $\sigma_n^2=\E S_n^2\to\infty$. Let $\phi(k)$ be the supremum of $|\PP(B\mid A)-\PP(B)|$ for past events $A$ through time zero of positive probability and future events $B$ from time $k$ onward. Take a nonincreasing $h(k)\downarrow0$ and a finite nondecreasing $L\ge1$. We assume
\[
 \E X_0^2 L(|X_0|)<\infty,
 \qquad A(x)=\sum_{1\le j\le\log_2 x}h(2^j)/\sqrt j\longrightarrow\infty.
\]
The rate class $\phi=O(h)$ allows any finite constant, fixed within each process.

\begin{theorem}[Moment criterion]\label{moment}
The limit $S_n/\sigma_n\Rightarrow N(0,1)$ holds throughout this class if and only if
\[
                     \log L(x)/A(x)\longrightarrow\infty.
\]
Under this condition $S_{\lfloor nt\rfloor}/\sigma_n$ converges to standard Brownian motion in $D[0,1]$ with the $J_1$ topology. Otherwise there is a sequence in the class for which no deterministic affine normalization gives a nonconstant full limit.
\end{theorem}

To keep track of the multiplier, put $R_\phi=\liminf_{x\to\infty}\log L(x)/A(x^2)$. We use natural logarithms except for explicit bases.

The square in the denominator matters for numerical constants. Let $d_*$ be the infimum of $d$ allowing failure of the standard variance-normalized CLT with $\phi(k)\le d h(k)$ at all lags. Define $d_{\rm aff}$ by requiring failure of every nondegenerate full affine limit.
Both infima are over positive constants and equal infinity for an empty set.

\begin{theorem}[Rate constants]\label{constants}
\[
 \boxed{\quad \frac{\log4}{18\sqrt6}R_\phi\le d_*\le d_{\rm aff}
                      \le 2e\sqrt5\, R_\phi .\quad}
\]
The lower bound also guarantees the Brownian limit for $d<(\log4)R_\phi/(18\sqrt6)$.
\end{theorem}

Theorem~\ref{moment} follows since $A(x)\le A(x^2)\le 2A(x)+O(1)$ by monotonicity. For $h(k)=(\log(e+k))^{-1/2}$ we have $A(x^2)\sim\log\log x/\sqrt{\log2}$. With $L(x)=(\log(e+x))^u$ this gives $R_\phi=u\sqrt{\log2}$. For each fixed $u>0$ a small enough multiplier suffices and a large enough one allows failure. The bounds do not determine the transition at a fixed multiplier.

The extra moment interpolates between two familiar regimes. If the dyadic rate cost is finite, the rate alone suffices. At the other extreme a moment of order $2+\epsilon$ suffices under $\phi$-mixing with no prescribed speed, by Ibragimov's maximal correlation theorem \cite{ib}. Here $A(x)=O_h(\sqrt{\log x})$, so the second assertion is consistent with the criterion. For $\rho$-mixing, Peligrad \cite{pe87} and Matsui \cite[Theorems~1.2 and 2.2]{mat} compare extra integrability with accumulated dyadic correlations. Simply inserting $\rho\le2\sqrt\phi$ into such a comparison gives a different cost. The common past of many future tests is what permits the weight $1/\sqrt j$ here.

\subsection{From a marginal tail to a block sum}
Peligrad \cite{pe85} proved the invariance principle under a stationary Lindeberg condition. At height $\epsilon\sigma_n$ the weighted moment can pay for the factor $n/\sigma_n^2$ in that condition if $\log L$ dominates the logarithmic loss of variance. This explains the argument $x^2$ in the definition of $R_\phi$. In the opposite direction an observation of order $\sqrt n$ occurring with probability $1/n$ can dominate if earlier fluctuations are small enough. We use bounded corrections with fresh noise, as in the approach to counterexamples in \cite{ad}, and optimize how the corrections are distributed over the available lengths. The loss of variance per observation is relevant already in Herrndorf \cite[Remark~4.3]{herr}. The amount of loss allowed by the prescribed envelope, and the cost of realizing it with a given marginal moment, both enter our constants.

The rate-only result in \cite{ok-uniform-mixing} uses a fixed multiple of the square-root scale. Here that multiple may tend to zero. We give the estimates needed for the moving scale below. For comparison, Ibragimov's theorem \cite{ib} and the relation between mixing coefficients \cite{br} give a rate-only criterion via $\sum\sqrt{\phi(2^j)}<\infty$.

Choose the spatial scale at each length to keep the same small amount of a bounded variance test visible. On a doubling which loses scale, the positive correction in the averaging inequality forces the contribution near the cutoff to disappear. Consequently on exactly the steps that matter the interaction behaves to first order like a product. The two sides of a cut then give two geometric factors in the covariance of the tests. This yields a direct quantitative estimate of the total loss.

\section{How much scale is lost in one doubling?}
Write $Z_l=S_l-S'_l$ for the difference of two independent copies. Put $m=6$, $u_R(z)=\min(|z|,R)$ and $f_R(z)=u_R(z)^2-u_R(z)^{2m}/(mR^{2m-2})$. The function lies between $u_R^2/2$ and $u_R^2$. We record the comparison estimates with their proofs to specify the uniformity used here.

\begin{lemma}[Capped second moments]
For independent symmetric identically distributed $A_1,A_2$ with $\E u_R(A_1)^2\le C$ and $R\ge1$,
\[
 \E f_R((A_1+A_2)/\sqrt2)\ge \E f_R(A_1)
 +c_m R^{2-2m}\E u_R(A_1)^{2m}-C'R^{2-2m}.\tag{P1}
\]
Write $H_l(T)=\E\min((Z_l/T)^2,1)$ and $q_0=2/3$. If $N=2^s l$, $l$ and $T$ sufficiently large, and $H_N(T)\le1/16$, then
\[
 H_l(T)\le C''(q_0^s H_N(T)+T^{-2}).\tag{P3}
\]
For all large $j$, $H_{2^j}(2^{j/4})>1/16$.\hfill\textup{(P4)}
\end{lemma}

\begin{proof}
Average over the sign of the second summand. For $u=u_R(x),v=u_R(y)$,
\[
 R^{10}\{f_R((x+y)/\sqrt2)+f_R((x-y)/\sqrt2)-f_R(x)-f_R(y)\}
 \ge (u^{12}+v^{12})/8-C_0(u^{10}v^2+v^{10}u^2).
\]
Inside the square $|x|,|y|\le R$ expand the polynomial, a lower bound even outside the cutoff. The pure coefficient is $31/192$ and every mixed monomial is bounded by the mixed sum. For $|x|\ge R$ and $|y|\le R/100$ divide the braces by $R^2$ to get at least $2f_1(.99/\sqrt2)-f_1(1)-.01^2>.14$. For larger $|y|$ increase $C_0$, and use symmetry. Independence and $C_0 C u^{10}\le u^{12}/16+C'$ give (P1).

Set $d_l(t)=1-|\E e^{itS_l}|^2$. Delete the first $K$ terms from the second of two adjacent length-$l$ blocks, where $2\sqrt{\phi(K)}\le1/16$. The centered conditional expectation operator across the gap has norm at most $2\sqrt{\phi(K)}$ \cite{br}. The error in factoring the two exponentials is at most
$\sqrt{d_l}((\sqrt{d_l}+b)/16+b)\le d_l/8+O(t^2)$ with $b=K|t|\|X_0\|_2$. Hence $(7/8)d_l\le 1-\sqrt{1-d_{2l}}+O(t^2)$ and
\[
 d_l(t)\le q_0 d_{2l}(t)+C_1t^2\quad(d_{2l}(t)\le1/4). \tag{P2}
\]
On $|t|\le1/T$ we have $d_N(t)\le2H_N(T)$. Iteration stays below $1/4$ for large $T$. Integrate at $t=u/T$ over $0\le u\le1$ and use $1-\sin z/z\ge\min(z^2,1)/8$ to get (P3). If (P4) failed, iterate (P2) at $t=2^{-j/4}$ down to a fixed dyadic length $l$ with $\sigma_l^2>3C_1$. Dividing by $t^2$ gives $\sigma_l^2\le3C_1$ in the limit since $q_0\sqrt2<1$.
\end{proof}

\subsection{The active scales}

Set $R_j=j^{1/8}$. Choose $0<\delta<1/32$. For every large $j$ choose a deterministic $T_j$ with
\[
 T_j\ge2^{j/4},\qquad \E f_{R_j}(Z_{2^j}/T_j)=\delta.
\]
This is possible by (P4), continuity and decay to zero as $T_j$ increases. Call $j$ active if $c_j=\sqrt2 T_j/T_{j+1}\ge1$. Fix an active $j$, set $T=T_{j+1}$, $R=R_j$, and put $Y=Z_{2^j}/T$. Deleting the first $\ell_j=2^{j-\lceil12\log_2 j\rceil}$ terms of the future half and comparing to independent halves, with (P1) applied to $\sqrt2Y$, gives
\[
 \delta+\epsilon_j\ \ge\ \E f_R(\sqrt2Y)
       +c_m R^{2-2m}\E u_R(\sqrt2Y)^{2m},\quad
 \epsilon_j=e_j+O(j^{-10/8}+j^{1/4-3}),                     \tag{1}
\]
where the deterministic error can be taken nonnegative.
Here $e_j$ is the absolute change in the expected $f_R$ of the normalized combined sum on making the halves independent after deletion. Indeed $R^2 H_{2^{j+1}}(RT)\le 2\delta$ and $H_{2^{j+1}}(T)\le 2\delta$. Hence (P3) bounds $\E u_R(\sqrt2Y)^2$ uniformly and gives $H_{\ell_j}(T)=O(j^{-6})$. Deletion costs $O(R^2 j^{-3})$ in either law by the range and Lipschitz bounds. We used $f_{R_{j+1}}\ge f_R$.

Only the interaction $I_R(x,y)=f_R(x+y)-f_R(x)-f_R(y)$ contributes to $e_j$. Since $f_R'$ is uniformly Lipschitz and $|f_R'|\le2R$, we have
\[
 |I_R(x,y+z)-I_R(x,y)|\le C u_R(x)u_R(z).
\]
For both arguments small integrate the derivative difference. If one is large use the Lipschitz bound in the other, and if both are large use the range bound.

We claim $\epsilon_j=o(1)$. To check this without a restriction on the power of logarithmic decay, compare the joint and independent laws after deletion. Their total variation is at most $r=2\phi(\lfloor2^{j/2}\rfloor)$. Their absolute difference measure has past marginal at most $2r$ times the past law by conditioning, and future marginal at most twice the future law. The interaction bound $|I_R(x,y)|\le C u_R(x)u_R(y)$ and Cauchy--Schwarz thus give $e_j\le C\sqrt r$. The two capped second moments are bounded by (P3), using the triangle inequality for $u_R$ to subtract the deleted piece.

As $\E f_R(\sqrt2 Y/c_j)=\delta$, monotonicity forces the positive term in (1) to be $o(1)$. In particular, writing $[z]_R=\max(-R,\min(z,R))$,
\[
 \E [Y]_R^2=\delta/2+o(1),\qquad
 R^2\PP(|Y|>\alpha R)=o(1)\quad(\alpha>0).
\]
Indeed the clipped square of $\sqrt2Y$ differs in mean from its test by $o(1)$, and changing the clipping level by a fixed factor costs $o(1)$. For $c\ge1$, direct subtraction at the capped argument gives
\[
 f_R(z)-f_R(z/c)\ge (1-c^{-2})
            (u_R(z)^2-R^{2-2m}u_R(z)^{2m}).
\]
It follows first that $c_j\to1$ on active steps and then that
\[
 \log c_j^2\le(1+o(1))\epsilon_j/\delta .                  \tag{2}
\]

\lead{A finite grid at an active length} Subdivide a half of length $2^j$ into any fixed dyadic number $b$ of equal cells. Divide sums by $T$ and clip at $R$. Then a cell has second moment $\delta/(2b)+o(1)$ and disjoint cells have covariance $o(1)$. The same holds for a fixed union, adding the corresponding variances.

Here are details to justify clipping at a growing threshold. For any prefix the estimate $R^2\PP(|\text{prefix}|>\alpha RT)=o(1)$ in original units follows from the half-block bound. Leave a fixed gap at the end of the prefix with paired mixing less than $1/4$, then require the remaining sum to have the same weak sign. Its conditional probability is at least $1/4$ by symmetry. The gap larger than $\alpha RT/2$ costs $O(1/(RT)^2)$ in probability. Stationarity gives the estimate for each cell. Thus the clipped sum differs in $L^2$ by $o(1)$ from the sum of the clipped cells, since the difference is $O_b(R)$ and requires some cell exceeding $R/b$. Their second moments are bounded by (P3). Removing $\fl{\sqrt T}$ terms or fewer if needed at the start of each cell costs $o(1)$ in $L^2$ after clipping. The number removed can alternatively be chosen as $\min(\fl{\sqrt T},\fl{2^{j/2}})$ to ensure the gap fits. Apply the one-cut covariance inequality to the retained cells. Each clipped variable is centered by symmetry, so disjoint covariances vanish asymptotically. Summing gives the claimed variances. This reasoning also gives $o(1)$ covariance for disjoint cells from two active levels a fixed distance apart, each clipped and scaled in its own units, by using the smaller deletion length.

\section{A single stopped sum for overlapping tests}
Let $J\le j<4J$ with $J$ large, allowing restriction to any subset of the active indices. Write $k_J=2^{\lfloor J-20\log_2(4J)\rfloor}$ and $r=2\phi(k_J)$. Fix a positive integer $H$. Align all comparisons at time zero. Put $x_j$ equal to the normalized past half and $y_j$ equal to the future sum on $(2^{j-H},2^j]$ in units of $T_{j+1}$. For now use tests of
\[
 I_R(x_j,y_j)=f_R(x_j+y_j)-f_R(x_j)-f_R(y_j).
\]
Choose one deterministic sign per index so that the joint-minus-product expectation of the full interaction after deletion becomes nonnegative and center each test in the marginal future law at the fixed past parameter. Call the result $g_j$. Fill all other positions with zeros. All second moments of these tests below are computed in the product of past and future laws unless the past is explicitly frozen.

By the cell estimate,
\[
 g_j=\pm 2[x_j]_{R_j}[y_j]_{R_j}+o_{L^2}(1).                 \tag{3}
\]
Indeed on $|x|,|y|\le\alpha R$, $0<\alpha<1/2$, the second derivative of $f_R-z^2$ has size $O_m(\alpha^{2m-2})$ on the relevant interval. The interaction error there is bounded by that constant times $|xy|$. On the complement use $|I_R|\le C_m u_R(x)u_R(y)$ and the vanishing capped second moments there, separately under the two marginal laws. Take $j$ then $\alpha$ to their limits. Centering is a contraction and the clipped product is already centered in the future.

For $i<j$ active with fixed $d=j-i$, partition the larger half into $2^{H+d}$ cells and the smaller into $2^H$ so their mesh agrees. Only corresponding cells contribute asymptotically to a covariance. For the past halves, Cauchy--Schwarz on each coincident cell bounds the absolute covariance by $(\delta/2)2^{-d/2}+o(1)$. The bound holds also for the two future intervals, which omit some cells. The signs in (3) cannot increase this product bound. To spell out the factor, there are at most $2^H$ common cells on either side. Their contribution is bounded by
\[
 2^H\sqrt{\frac{\delta}{2\cdot2^H}\frac{\delta}{2\cdot2^{H+d}}}
 =\frac{\delta}{2}\,2^{-d/2}.
\]
Under the product law the two covariance estimates multiply. Thus the bound does not require a comparison between the two normalizers $T_{i+1}$ and $T_{j+1}$ at distinct active indices. Consequently
\[
 \E g_j^2\le\delta^2+o(1),\qquad
 |\E g_i g_j|\le\delta^2 2^{-d}+o(1).
\]

\subsection{Translation under the marginal law}
For a fixed past recall that $x_j$ is the symmetrized sum on $[1-2^j,0]$ in units of $T_{j+1}$. Write $a_j=u_{R_j}(x_j)$. At depth $\nu$ use the increment of $I_{R_j}$ when the future interval $(2^{j-\nu+1},2^j]$ is extended to $(2^{j-\nu},2^j]$, in the same units. Center under the future marginal, with any deterministic sign, and denote the test by $g_{j\nu}$. By (P3) on the added piece and the interaction bound, $\|g_{j\nu}\|_2\le C a_j q_0^{\nu/2}$ for $1\le \nu\le\lceil12\log_2 j\rceil$, and $\E a_j^2\le C$. For $J\le i<j<4J$,
\[
 |\E_{\rm future}g_{i\nu}g_{j\nu'}|\le C a_i a_j q_0^{\nu/2}\theta^{j-i}
 \qquad(\theta<1). \tag{T}
\]
Indeed translate both tests together by $v2^{i+1}$ for $0\le v<2^s$, $s=\lfloor(j-i)/2\rfloor$. The marginal covariance is unchanged. The short translates are at least $2^i$ apart, so their average has norm at most $(3/4)^{s/2}\|g_{i\nu}\|_2$ by bisection, since the paired correlation is eventually below $1/2$. The change of the long test has norm at most $C a_j(q_0^{(j-i)/4}+s/T_{j+1})$. Indeed each endpoint shift splits in binary into at most one interval of each length $2^u$, $i+1\le u\le i+s$. By (P3) its capped normalized norm is $O(q_0^{(j+1-u)/2}+1/T_{j+1})$. Sum using subadditivity of the cap. Cauchy--Schwarz applied to the short average and then to the translation errors proves (T). No translation of the conditional law is used.

For frozen past write $W^2$ for the largest marginal future second moment of any suffix of the sum of tests. Then
\[
 \E W^2\le 3\delta^2(3J+O(1))+o(J).                         \tag{4}
\]
To verify the supremum in this formula, first bound the integrated second moment of the whole sum. For each fixed lag use (3). For arbitrary lags (T) gives
\[
 \E_{\rm past}|\E_{\rm future} g_i g_j|\le C_H\theta^{j-i},\qquad \theta<1 .
\]
Indeed one can telescope up to $H$ and apply the proof of (T) to each pair of the finitely many shell increments, using the same shifts for both tests. The larger interval changes only at its endpoints, and the shorter translates are separated by $2^i$. This proof works for all pairs, including overlapping supports. For $J\le j<4J$ the scale errors $O(j/T_{j+1})$ are still exponentially small in $j-i$. Hence the full variance bound follows by summing $1+2\sum_{d\ge1}2^{-d}=3$.

The suffix variance is at most the full variance plus twice the sum of absolute conditional covariances crossing its initial break, since the complementary prefix variance is nonnegative. For lags up to fixed $D$ there are at most $D^2$ such pairs at any break. Each costs $O(J^{1/2})$ by boundedness. The longer lags cost $O_H(J\theta^D)$ in expectation even after summing over all pairs. Take $J$ then $D$ to infinity to obtain (4). This order matters. For fixed lag the estimate after (3) concerns the signed covariance integrated over the past. An absolute value inside that past expectation could lose one decay factor. Only the pairs that cross a break were charged in absolute value.

\lead{Stopping with a buffer} After revealing through physical time $2^i$, predict only the suffix starting at index $i+H+1$. Include the prediction of the entire sum given the original past. Every such suffix is separated by at least $k_J$ from its predicting history, for large $J$. Call the maximum essential prediction bound $D'$ for this finite collection, with the past parameters still fixed. Put $B=\max_j\|g_j\|_\infty=O(J^{1/4})$.

In any such suffix stop on first crossing $D'+HB+u W$ in absolute value. Complete the stopped sum by including the next $H$ tests or whatever remains. At a crossing at $l$, the history through time $2^l$ knows the crossed value. The intervening $H$ terms cost at most $HB$ and the rest has conditional mean of magnitude at most $D'$. Conditional Jensen and disjointness give unconditional crossing probability at most $1/u^2$. Given the starting history it is at most $1/u^2+r$. The completed stopped sum is a function of the suffix and bounded by $D'+(2H+1)B+uW$. The conditional and unconditional means of the completed sum differ by at most $2r$ times its bound. The two omitted forecasts together cost at most $(2/u^2+r)D'$. More precisely, the event of first crossing at $l$ is measurable through $2^l$. The sum omitted on that event begins at $l+H+1$. Condition first through $2^l$, where its forecast is bounded by $D'$, then on the starting history. This does not require the $H$ intervening terms to be known at the crossing. Thus
\[
 (1-3r-2/u^2)D'\le 2r((2H+1)B+u W).
\]
The case $W=0$ is trivial. After eliminating $D'$, extend the resulting prediction bound for the original unstopped tests from a countable dense set of parameters by bounded convergence, using the exact maximum of the finitely many suffix norms. The crossing indicator need not be continuous. With $u=\sqrt6$ and (4), averaging gives a bound
\[
                 (3\sqrt6+o(1))\,r\,\delta\sqrt{3}\sqrt{3J} .
\]

For each omitted depth $\nu>H$, split the indices modulo $\nu+1$. In each class the future intervals are separated by $k_J$. Apply the same stopping argument with zero buffer. By (T), the squared suffix norm is at most $Cq_0^{\nu/2}\sum a_j^2$, summing over the class. Its expected square root for a class of size $l$ is at most $Cq_0^{\nu/4}\sqrt l$. Sum over classes by Cauchy--Schwarz. The bounded-test term contributes $O(r J^{1/4}\log^2 J)$ in total, so the omitted cost is at most
\[
 Cr\sqrt J\sum_{\nu>H}\sqrt{\nu+1}\,(2/3)^{\nu/4}
       +o(r\sqrt J).
\]
With these increments restored, the sum of the signed, marginally centered tests has expectation $\sum_j e_j$ under the joint law. Indeed the increments telescope for each fixed past, and their centering subtracts precisely the product expectation. The separation $k_J$ is valid since the depth is at most $\lceil12\log_2(4J)\rceil$. Take $J$ then $H$ large. Summing (2), with the summable deterministic errors over all lengths kept separately, the coefficient per $\sqrt{3J}\,\phi(k_J)$ can therefore be taken arbitrarily close to $6\sqrt{18}$ from above. The factors are $2u/(1-2/u^2)=3\sqrt6$, the $\sqrt3$ from the covariance sum, and $2$ for the independent copy. The factor $\delta$ in the norm cancels the divisor in (2).

\lead{Average the starting position} Use the disjoint groups $[J,4J)$ with $J=4^{l+U}$, integer $l$ and $U$ uniform on $[0,1]$, starting above a sufficiently large fixed cutoff. The omitted initial segment is bounded independently of $U$. The last group may be partial. A group of logarithmic starting positions of length $d(\log J)$ has expected count $d(\log J)/\log4$, since integration over $U$ partitions the logarithmic axis into consecutive unit intervals in base four. The preceding bound works with real endpoints, using the integer indices inside them. Average the deterministic bound through index $b$ over $U$. For large fixed $J_0$ the expected sum of group costs without their coefficient is at most
\[
 \frac{\sqrt3}{\log4}\int_{J_0}^{b}
       \phi(2^{\lfloor t-20\log_2(4t)\rfloor})\,\frac{dt}{\sqrt t} .
\]
The substitution $v=t-20\log_2(4t)$ has derivative tending to one and $v/t\to1$. Under $\phi\le d h$ the integral is bounded by a constant plus $(1+o(1))d A(2^b)$, by summing unit intervals of $v$. This argument allows arbitrary sudden drops in $h$.

Now $\log(2^b/T_b^2)$ increases by $\log c_j^2$ from $j$ to $j+1$, and inactive steps may be ignored. Since $\delta\le2\sigma_{2^b}^2/T_b^2$, the estimate $\sigma_n\ge\sqrt{1-1/16}\,\sigma_{2^b}-K\|X_0\|_2$ for $2^b\le n<2^{b+1}$ (omit up to $K$ terms after $2^b$ and use the correlation bound) yields
\[
 \limsup_{n\to\infty}\frac{\log(n/\sigma_n^2)}{A(n)}
        \le \frac{18\sqrt6}{\log4}\,d .                   \tag{5}
\]
Because $A(n)=O_h(\sqrt{\log n})$, we have $(\epsilon\sigma_n)^2\ge n^{1-o(1)}$ for each fixed $\epsilon>0$. Monotonicity of $h$ gives $A((\epsilon\sigma_n)^2)\ge(1-o(1))A(n)$ by comparing the prefix and full weighted averages. If the right side of (5) is below $R_\phi$, then $n/\sigma_n^2\le L(\epsilon\sigma_n)$ eventually. The stationary Lindeberg bound follows since
\[
 \frac n{\sigma_n^2}\E X_0^2\1_{\{|X_0|>\epsilon\sigma_n\}}
 \le \E X_0^2L(|X_0|)\1_{\{|X_0|>\epsilon\sigma_n\}}\to0.
\]
Peligrad's theorem \cite{pe85} now gives the Brownian limit. This proves the lower bound. \hfill\(\square\)

\section{How to spend a tail bound}
For the converse in the forward class, we solve the associated finite budget problem and then track the costs of the filters.
Mixing controls sums of squares, whereas attenuation depends on a sum of weights. In squared coordinates this is separable optimization under ascending linear constraints, a class treated by Padakandla and Sundaresan \cite{pad}. We give the direct majorant proof for this objective. The estimate (6) and the subsequent concatenation connect the finite optimum to a single stationary process. The optimization in Figure~\ref{fig:major} shows how smoothing unequal slopes can increase the latter sum.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[x=2cm,y=.45cm]
\draw[->] (0,0)--(4.48,0) node[right] {$k$};
\draw[->] (0,0)--(0,9) node[above right] {prefix of squares};
\draw[dashed] (0,0)--(1,4)--(2,5)--(3,7)--(4,8);
\draw[very thick] (0,0)--(1,4)--(3,7)--(4,8);
\foreach \x/\y in {0/0,1/4,2/5,3/7,4/8} {
 \fill (\x,\y) circle(2pt);
 \node[below] at (\x,0) {$\x$};}
\node[above left] at (1,4) {$4$};
\node[above left] at (2.48,6.24) {$3/2$};
\node[above] at (3.5,7.78) {$1$};
\node[below] at (2,4.88) {$5$};
\end{scope}
\end{tikzpicture}
\caption{For squared tail bounds $8,4,3,1$ the required prefixes are $0,4,5,7,8$. The majorant replaces slopes $1,2$ by $3/2,3/2$. This increases the sum of square roots and respects the prefix at 2.}\label{fig:major}
\end{figure}

\begin{lemma}[Optimal weights]
Given $H_1\ge\cdots\ge H_b>0$, let
\[
 G_b=\max\left\{\sum_{i=1}^b x_i:\ x_i\ge0,\
        \sum_{j=i}^b x_j^2\le H_i^2 \ \text{for every }i\right\}.
\]
Set $H_{b+1}=0$. Draw the least concave majorant of the points $(k,H_1^2-H_{k+1}^2)$, $0\le k\le b$. The square roots of its successive unit slopes maximize the sum.
\end{lemma}

\begin{proof}
Indeed total squared mass must be saturated, since one can always put any remainder in the first entry. Thus the constraints are lower bounds on prefixes of the squares. The majorant meets both endpoints, its slopes $v_i$ are positive, and it meets a prescribed lower bound wherever the slopes decrease. For any feasible squares $y_i$ with saturated total, the tangent bound for the square root gives
\[
 \sum_i(\sqrt{y_i}-\sqrt{v_i})
 \le\sum_i\frac{y_i-v_i}{2\sqrt{v_i}}\le0 .
\]
The second inequality is summation by parts. The multipliers increase only where the prefix of $y-v$ is nonnegative. Indeed, writing $D_j=\sum_{i\le j}(y_i-v_i)$ and $p_i=1/(2\sqrt{v_i})$, the sum is $p_bD_b-\sum_{j<b}(p_{j+1}-p_j)D_j$. Here $D_b=0$, and a strict increase forces contact with the prescribed prefix at $j$.
\end{proof}

\lead{A lower estimate without drawing the majorant} Put $\Delta_i=\sqrt i-\sqrt{i-1}$. Then
\[
 G_b\ge\sum_{i=1}^b\Delta_i H_i .\tag{6}
\]
To prove this, spread the squared mass $w_j=H_j^2-H_{j+1}^2$ equally over sites $1,\ldots,j$. Thus $x_i^2=\sum_{j\ge i}w_j/j$ is feasible. Write $H_i$ as the Euclidean norm of $(\sqrt j\sqrt{w_j/j})_{j\ge i}$ and use $\sqrt j=\sum_{k\le j}\Delta_k$. The triangle inequality gives
\[
 H_i\le\sqrt i\,x_i+\sum_{k>i}\Delta_k x_k .
\]
Multiply by $\Delta_i$ and sum. The coefficient on $x_k$ is $\Delta_k(\sqrt k+\sqrt{k-1})=1$.

\lead{Relating the finite cost to the prescribed envelope} Use windows $N_i=16^i$ and $H_i=h(2N_i)$. For a large parameter $X$ take $b=\lfloor\log_{16}X^2\rfloor-b_0$, with $b_0$ a sufficiently large fixed integer. For all large $X$, $4b+4\ge\log_2(X^2)-4b_0$. Group dyadic indices $4i+1,\ldots,4i+4$ and use $\sum_{j=4i+1}^{4i+4}j^{-1/2}\le4(\sqrt{i+1}-\sqrt i)$. The omitted final $O_{b_0}(1)$ terms cost $O_{h,b_0}(1)$. The preceding formula gives
\[
                     G_b\ge A(X^2)/4-O_{h,b_0}(1).                     \tag{7}
\]
The loss of an arbitrary fixed initial segment in the maximizer is bounded uniformly in $b$ by Cauchy--Schwarz.

\lead{Using almost the whole finite optimum at every chosen stage} Fix $\zeta\in(0,1)$. At a stage with terminal index $b_s$ sufficiently large, use a maximizing vector for $G_{b_s}$, discard its initial segment before the stage, and scale by $\zeta$. Past the stage choose the next starting index $a_{s+1}$ so large that $H_{a_{s+1}}\le\sqrt{1-\zeta^2}\,H_{b_s}$. All skipped indices get zero. The resulting infinite sequence $u_i$ satisfies
\[
                        \sum_{j\ge i}u_j^2\le H_i^2 .
\]
Indeed the assertion holds by backward induction for every finite concatenation. At a retained index the current block consumes at most $\zeta^2 H_i^2$ and the remainder at most $(1-\zeta^2)H_{b_s}^2$. On skipped indices use monotonicity. Take limits. The start of a stage is chosen before increasing its terminal parameter $X=z_s$, so (7) gives available sum at least $(\zeta/4-o(1))A(z_s^2)$, even with arbitrarily large prescribed gaps between successive stages.

\section{Reducing the old fluctuations}
At the start of an operation let $x_l$ be a centered function of independent site variables from $l-m$ through $l$, with $m$ a power of 16. Write $A_n(x)=\sum_{l=1}^n x_l$ and $v(x)^2=\lim_n n^{-1}\E A_n(x)^2$. This is the sum of the covariances at lags $-m,\ldots,m$. In particular $v$ is a seminorm and subtracting a fixed average of translates from $x$ gives a signal of zero seminorm. Maintain
\[
 v(x)\le t,\qquad \|A_m(x)\|_4\le D t\sqrt m,\qquad D=10^5.
\]
Start with independent fair signs, $t=m=1$. For $N/m\to\infty$ integral, uniformly under these bounds,
\[
 \E A_N(x)^4\le (3+o(1))t^4 N^2. \tag{F1}
\]
Indeed the $N/m$ successive block sums are 1-dependent. The total variance is $Nv(x)^2+O(D^2t^2m)$ by counting neighboring pairs. In the fourth cumulant only ordered quadruples with successive sorted gaps at most one survive independence. There are at most $192 N/m$, each bounded by $4D^4t^4m^2$.

Use a list of increasing windows $N_i=16^i$ with $N_{\min}/m$ sufficiently large and nonnegative weights $a_i$ summing to one. For a fresh independent noise sequence $\xi$ and ratio $q_i=q'$ common to this operation set
\[
 \begin{split}
 U_{i,l}&=N_i^{-1}\sum_{r=1}^{N_i} x_{l-r},\quad V_{i,l}=[U_{i,l}]_{Ct/\sqrt{N_i}},\\
 y_l&=x_l+q't\xi_l-\sum_i a_i(V_{i,l}-\E V_{i,l}).
 \end{split}\tag{F2}
\]

Use fresh compactly supported variance-one innovations having square-root density $g$ satisfying $2\|g'\|_2\le1+\epsilon$ for arbitrarily small fixed $\epsilon>0$. Multiply the square root of the standard Gaussian density by an even smooth cutoff equal to one on $[-R,R]$ and zero outside $[-2R,2R]$, normalize in $L^2$ and rescale to variance one. The original derivative norm is $1/2$, and cutoff and rescaling errors tend to zero in the derivative norm by Gaussian tails. The fourth moments stay bounded.

Take
\[
 q=(2e)^{-1/2},\qquad C=\sqrt3/(4q),\qquad e^{-1/2}<\tau<1 .
\]
For an ordinary operation use standard deviation $qt$ and reset $t$ to $\tau t$. Smaller noise ratios $q'$ are allowed, with the same reset and clipping parameter $C$. The fourth moment count in (F1) gives $\E |U_i|^4\le(3+o(1))t^4/N_i^2$ uniformly as the minimum ratio $N_i/m\to\infty$. Since $(z-C)_+^2\le z^4/(16C^2)$ for $z\ge0$,
\[
 \|U_i-V_i\|_2\le \frac{\sqrt{3+o(1)}}{4C}\frac{t}{\sqrt{N_i}} .
\]
A centered error of memory $N_i+m$ has $v$ at most $\sqrt{N_i+m+1}$ times its one-site norm by splitting into independent residue classes and Cauchy--Schwarz. The independent innovation contributes in quadrature. Therefore
\[
 v(y)^2\le\big(q^2+3/(16C^2)+o(1)\big)t^2=(e^{-1}+o(1))t^2 .
\]
Taking the window ratio sufficiently large depending on $\tau$ gives $v(y)\le\tau t$. The fourth-norm bound at the new memory $16N_{\max}$ is preserved by summing over residue classes. In fact a sum of $r$ independent centered variables bounded by $b$ has fourth norm at most $2b\sqrt r$. Applying this modulo $2N_i+1$ and summing the class norms gives at most $4\sqrt3 Ct\sqrt{16N_{\max}}$ for each centered average. Add (F1) and the noise norm. The bound follows since $C<2$, $q<1$ and $\tau>1/2$. The required skipped length in index units is fixed.

\subsection{Uniform mixing for the entire construction}

Impose $a_i\le q_i\eta u_i$ on each filter weight, with $q_i$ the actual noise ratio and $\eta>0$. For any finite construction we claim
\[
 \phi(k)\le 2\|g'\|_2 C\sqrt{5/3}\,\eta h(k).
\]
Indeed the squared standardized displacement is at most $4C^2(5/3)\eta^2\sum_{2N_i\ge k}u_i^2$. The affinity loss is at most half this times $\|g'\|_2^2$, and total variation squared is at most twice that loss. The first eligible index has $H_i\le h(k)$.

To verify the displacement bound, fix two histories of all innovations through zero and share the gap innovations. On $[k,l]$ expose the initial variables, marks and each operation's outputs in order, keeping its fresh noise hidden. At a common history of exposed outputs, the old future inputs agree. A window can differ only for the first $N_i$ observations and only if $N_i+m\ge k$. Its standardized displacement is bounded by $2Ca_i/(q_i\sqrt{N_i})$. The indicators of the first $N_i$ sites normalized in $\ell^2$ have inner products $4^{-|i-j|}$ before restriction, with row sum at most $5/3$. This proves the asserted bound summed across operations.

The next estimate is the translation bound behind Hellinger differentiability, see \cite{poll}. We need a finite shift inequality that remains valid when a shifted density vanishes. For a shift $z$ the affinity loss is $\|g-g(\cdot-z)\|_2^2/2\le z^2\|g'\|_2^2/2$. Losses add as upper bounds by multiplying affinities within each operation, then integrating the last conditional density pair first. This step also covers zeros of the compactly supported densities. For prefix densities $p_0,p'_0$ and conditional densities $p_1,p'_1$, the joint affinity equals
\[
 \int \sqrt{p_0(v)p'_0(v)}
     \left(\int\sqrt{p_1(w\mid v)p'_1(w\mid v)}\,dw\right)dv .
\]
A uniform conditional loss $\lambda$ thus reduces the prefix affinity by at most $\lambda$. On prefixes where either density vanishes the integrand is zero, so the conditional comparison is needed only at common prefixes. Averaging the shared gap and projecting cannot increase total variation. An observed past event only changes the mixture of histories. This proves the bound uniformly even for arbitrarily rare past events.

\subsection{Incompatible limits}

Within a stage take successive available weights up to total one, reducing the last if needed. Each ordinary operation uses $1/(q\eta)+o(1)$ of the $u$ sum, including its skipped indices and rounding, since $u_i\le H_i\to0$. After mark $s$ use ratio $q/s^2$ for the first $s$ operations of the next stage. Their total cost is bounded in terms of $s$ before choosing the terminal parameter of that stage. Choose each terminal parameter sufficiently large that this initial cost, the cost of all discarded initial indices and the final incomplete operation are negligible relative to $A(z_s^2)$. More explicitly, if a filter requires $c$ skipped indices, start so late that $H_i\le\omega$ thereafter. An ordinary completed operation consumes at most $1/(q\eta)+(c+1)\omega$, and an unfinished one costs no more. At stage $s+1$ the first $s$ completed operations together consume at most $s^3/(q\eta)+s(c+1)\omega$. The start can also be taken beyond $\log_{16} n_s$. Let $\omega$ tend to zero along the stages, each time fixing the start before choosing the endpoint. Thus the number of ordinary operations is at least $(q\eta\zeta/4-o(1))A(z_s^2)$.

Take $z_s\to\infty$ through points realizing the finite lower limit $R_\phi$ in the statement. Put $n_s=16^{b_s+b_0}$ with $b_0$ large enough for (F1) at the final memory. For any
\[
             R_\phi/2<\kappa<(-\log\tau) q\eta\zeta/4
\]
use marks of size $e_s\sqrt{n_s}$ with $e_s=\exp(-\kappa A(z_s^2))$. The old parameter is $o(e_s)$ by the operation count. Choose the terminal points sufficiently sparse for $e_{s+1}\le 2^{-s}e_s$, $n_{s+1}\ge n_s^4$, and $\sum_s e_s^2 L(z_s)<\infty$. Use unsigned marks at odd stages and fair signed marks at even stages, with activation probability $1/n_s$ and subtraction of the unconditional mean at each site. The reset $t=2e_s$, $m=n_s$ preserves the bounds because the centered new mark has norm at most $e_s$ at one site and fourth norm at most $10e_s\sqrt{n_s}$ on its block by expansion.

In units $\sqrt{n_s}$ the sum before the mark costs $o(e_s)$ by (F1). All subsequent noises cost $O(e_s(s^{-2}+\tau^s))$ in $L^2$. Later averages cost at most a constant times $e_s\sum_{N_i>n_s}a_i\sqrt{n_s/N_i}=o(e_s)$ by the geometric lengths and $u_i\to0$. Later marks cost at most $\sum_{r>s}e_r=o(e_s)$. At a single site the noise norms are summable by geometric decrease within stages, the bounded shifts by summation over $N_i^{-1/2}$, and the centered marks by summation over $e_s$. Thus the one-site series converges in $L^2$, defining a stationary sequence. The mixing inequality passes first to bounded continuous tests on finite blocks and then to all events by regularity and cylinder approximation. Starting late makes the sum of squared capacities small enough that $\phi(1)<1/4$.

Divide by $e_s\sqrt{n_s}$. The count of marks tends to a Poisson variable $K$ of mean one. The limiting laws are $K-1$ and a sum of $K$ independent fair signs. Their supports are bounded on one side and on neither side, respectively. Tightness under any further affine change bounds the slopes by testing separated intervals of positive mass, and then bounds the translations. No subsequential slope can vanish for a nondegenerate limit. Hence no common limit exists. The selected standard deviations are asymptotic to $e_s\sqrt{n_s}\to\infty$ by the $L^2$ comparison. For all $n\ge n_s$ splitting after $n_s$ and omitting a fixed gap gives $\sigma_n\ge \sigma_{n_s}/2-O(1)$.

At a site only finitely many raw marks occur almost surely. The remaining terms are bounded by a deterministic constant, since the innovations have bounded support, the parameters decrease geometrically within each stage and $\sum e_s<\infty$. Increase the spacings so each $e_s\sqrt{n_s}$ dominates twice the sum of its predecessors. If the last active mark has large index $s$ then $|X_0|\le3e_s\sqrt{n_s}\le z_s$ on an event of probability at most $1/n_s$. Thus the moment costs at most a finite constant plus $9\sum_s e_s^2L(z_s)$, even for discontinuous $L$.

Let $\tau\downarrow e^{-1/2}$, $\zeta\uparrow1$ and $\epsilon\downarrow0$. For a nonempty interval of choices of $\kappa$ we need $\eta>2R_\phi/((-\log\tau)q\zeta)$. The infimum over these choices is $4R_\phi/q$. Multiplication by $C\sqrt{5/3}$ gives $2e\sqrt5\,R_\phi$, as claimed. \hfill\(\square\)

\end{document}